\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,fancyhdr}
\usepackage{xcolor}
\definecolor{link}{RGB}{19,67,103}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Classification and sharp stability of Boolean degree-one functions on binary matrices},
 pdfauthor={Luca Pezzullo},pdfsubject={Algebraic combinatorics},
 pdfkeywords={bilinear forms graph, Boolean degree one, binary matrices, FKN theorem, Fourier support, stability}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\wh}{\widehat}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries Classification and sharp stability of\\[4pt]
Boolean degree-one functions on binary matrices\par}
\vspace{11pt}
{\large Luca Pezzullo\par}
\vspace{4pt}
\textit{University of Padova, Italy}\\[1pt]
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[3pt]
31 December 2026
\end{center}
\begingroup\small
\noindent\textit{Preface on the use of AI.}
This work was developed with extensive use of OpenAI ChatGPT. The system contributed to formulating the results, finding and internally checking the proofs, searching the literature, designing and running supplementary computations, and drafting and revising the manuscript.
\par\medskip
\noindent\textbf{Abstract.}
We classify all Boolean functions on \(m\times n\) matrices over \(\mathbb{F}_2\) whose Fourier coefficients vanish at every matrix of rank greater than one. For \(m,n\ge2\), these are exactly the functions obtained as follows. Fix a nonzero column vector \(x\) and a nonzero row vector \(h\). For each of the two values of the bit \(hMx\), choose a Boolean function of \(Mx\) alone or of \(hM\) alone. This proves the classification of Boolean degree-one functions conjectured by Filmus and Ihringer for the binary bilinear forms graph (Conjecture~6.1 in their revised preprint). If a Boolean function has squared Fourier mass \(\varepsilon\) above rank one, it differs from such a rule on at most a fraction \(8192\sqrt{\varepsilon}\) of the matrices. The exponent \(1/2\) is optimal even for balanced functions on square matrices. The proof combines a weighted restriction to two rows with a comparison against rules obtained by changing one direction. We also count these degree-one functions by weight and give an affine restriction criterion over every finite field. The proofs are independent of computer calculations.
\par\endgroup

\newcommand{\pclass}{\mathcal C}
\newcommand{\SpaceM}{\mathcal M}
\section{The binary classification}
Let \(K=\F_q\), \(V=K^n\), \(W=K^m\) and \(\SpaceM=\Hom(V,W)\), with \(m,n\ge2\).
A function \(f:\SpaceM\to\R\) has \emph{degree at most one} if it is in the real span of the indicators of \(Mx=y\), with \(x\ne0\) and \(y\in W\). This is the degree convention for the bilinear forms graph. Its vertices are the matrices in \(\SpaceM\), adjacent when their difference has rank one.

Fix nonzero \(x\in V\) and \(h\in W^*\). The observations \(Mx\) and \(hM\) have a common scalar \(c=hMx\). Let \(\pclass_q(m,n)\) consist of all Boolean functions that can be obtained by fixing such a pair and, separately for each \(c\in K\), choosing a Boolean function of \(Mx\) alone or of \(hM\) alone on that level. Boolean functions take values in \(\{0,1\}\), including constants.

\begin{theorem}[Binary classification]\label{th:binary}
For all \(m,n\ge2\), the Boolean functions of degree at most one on \(\Hom(\F_2^n,\F_2^m)\) are exactly the members of \(\pclass_2(m,n)\).
\end{theorem}

For example, select any \(Mx\) values with \(hMx=0\) and any \(hM\) values with \(hMx=1\). Up to interchanging levels, this rule and single observations exhaust the possibilities. If either dimension is one, a single observation can return the entire matrix.

\paragraph{The geometric formulation.}
Set \(L=0\oplus W\) in \(V\oplus W\). Every \(n\)-space disjoint from \(L\) is the graph \(\Gamma_M\) of a unique matrix \(M\). For \(m\le n\), Conjecture~6.1 of Filmus and Ihringer~\cite[pp.~16--17, v4]{FI} uses \((\ell,k)=(m,n)\) and asks for a description by points and hyperplanes when \(m+n\) is sufficiently large at fixed \(q\). We use the correction in the remark after their Theorem~6.4.

The points outside \(L\) in a fixed \((m+1)\)-space through \(L\) have representatives \((x,y)\) with a common \(x\ne0\). The hyperplanes meeting \(L\) in a fixed \((m-1)\)-space have equations \(h(w)=z(v)\) for \((v,w)\in V\oplus W\), with a common \(h\ne0\). The events that \(\Gamma_M\) contains such a point or is contained in such a hyperplane are
\[
                    Mx=y,\qquad hM=z .
\]
The two events intersect exactly when \(hy=zx\), by extending \(x\) to a basis. Consequently the nonincidence condition in the conjecture means that the two types of selected events use disjoint sets of scalar levels. Points of \(L\) contribute empty events. Complementation is allowed by complementing the choice on each level. This proves that the family in the conjecture is exactly \(\pclass_q(m,n)\). Transposition interchanges the two sides. Theorem~\ref{th:binary} removes the dimension threshold for \(q=2\).

\paragraph{A finite restriction criterion.}
An \emph{affine section of size \(a\times b\)} is a function
\begin{equation}\label{eq:section}
        N\longmapsto f(M_0+\iota N\pi),\qquad N:K^b\to K^a,
\end{equation}
where \(\pi:V\to K^b\) is onto, \(\iota:K^a\to W\) is injective and \(M_0\in\SpaceM\) is arbitrary. This allows changes of bases before fixing the entries outside a rectangle.

\begin{theorem}[Finite restriction criterion]\label{th:finite}
Over every finite field, a Boolean function \(f\) belongs to \(\pclass_q(m,n)\) if and only if every affine section of size \(a\times b\) belongs to \(\pclass_q(a,b)\) for
\[
             (a,b)\in\{(2,2),(2,3),(3,2)\},\qquad a\le m,\quad b\le n .
\]
No degree assumption on \(f\) is needed in this criterion.
\end{theorem}

Filmus and Ihringer report a computer check for \(H_2(2,2)\) and \(H_2(2,3)\) just after their conjecture. Theorem~\ref{th:finite} explains why these suffice, as degree cannot increase on a section. Our proof of Theorem~\ref{th:binary} uses Lemma~\ref{lem:two} and the two-row case, known from Latin-square graphs~\cite{BCGG} and proved directly in Section~\ref{sec:base}. Once Theorem~\ref{th:binary} is known, testing membership for \(q=2\) requires only \emph{coordinate} squares of size \(2\times2\), with all possible fixings of the other entries. Indeed, the first step in the proof of Theorem~\ref{th:finite} detects any violation of the degree bound this way.

\paragraph{Stability.}
For a Boolean function \(f\) on binary matrices let \(P_1f\) be its real orthogonal projection onto the space of degree at most one, with all norms and probabilities taken under the uniform measure. Define
\[
   \varepsilon(f)=\|f-P_1f\|_2^2,\qquad
   \delta(f)=\min_{u\in\pclass_2(m,n)}\Pr[f\ne u].
\]
Theorem~\ref{th:binary} identifies the zero sets of these quantities. The next assertion concerns their rates of decay.

\begin{theorem}[Uniform stability with optimal exponent]\label{th:sharp}
For every \(m,n\ge2\) and every Boolean function on binary \(m\times n\) matrices,
\[
                 \varepsilon(f)\le\delta(f)\le 8192\sqrt{\varepsilon(f)} .
\]
The upper constant can be replaced by \(256\) when \(\delta(f)\le1/128\), and by \(22\) when \(\min(m,n)=2\). No exponent greater than \(1/2\) is possible uniformly, even among balanced functions on square matrices.
\end{theorem}

A function is \emph{balanced} if its mean is \(1/2\). The constants in the theorem are deliberately loose. The exponent describes the rate as the tail tends to zero.

\paragraph{Proof strategy.}
Sections~\ref{sec:matching}--\ref{sec:base} prove the exact classification independently of stability. We count the rules in Section~\ref{sec:count} and study a test on sixteen matrices in Section~\ref{sec:quant}. The test and the balanced examples there give concrete interpretations of the exponent.

The quantitative proof has two stages. First we bound the weight of triples of disjoint Fourier directions by restricting to two rows (Sections~\ref{sec:stab}--\ref{sec:coarse}). This forces a small tail to give a uniformly small distance to an exact rule. Next, take a closest rule and consider the signed error (Sections~\ref{sec:conc}--\ref{sec:finish}). If its projection has nearly all its energy, a fourth-moment bound forces large conditional means on some observations. Two distinct inputs with large corrections incur spectral error on their intersections. A single dominant direction can instead be used to change the closest rule, contradicting minimality unless its contribution is small. This yields the square-root bound.

\paragraph{Related work.}
For incidence and spectra see Delsarte~\cite{Del}, Guo~\cite[preprint, Theorem~2.10]{Guo} and Ihringer~\cite[preprint, \S6.2.1]{Ihr}. In the concluding discussion of their work on Grassmann graphs, Filmus and Ihringer~\cite{FIG} ask about extensions to other association schemes and single out the bilinear forms graph as a case in which their Theorem~3.1 fails.

Theorem~\ref{th:sharp} is a stability result in the sense of Friedgut, Kalai and Naor~\cite{FKN}. A square-root rate without a bias assumption has precedents. For disjoint blocks of independent uniform bits, Rubinstein and Safra~\cite[Corollary~4.1]{RS} give a squared error bound of order \(\varepsilon/\operatorname{Var}(f)\) for approximation by a single block, where \(\varepsilon\) is the mass outside the block-additive subspace. Rounding to the nearest bit costs at most a factor of four. For permutations, Filmus~\cite[Theorem~1.5]{Sn} obtains an error of order \(\varepsilon/\lambda\) to a dictator for squared distance \(\varepsilon\) from the linear subspace when \(\lambda=\min(\E f,1-\E f)\) is at least a sufficiently large multiple of \(\sqrt\varepsilon\). In each setting, combining the estimate with approximation by a constant gives a square-root bound, and at balance the error is linear in \(\varepsilon\). In the matrix setting even balance allows \(\delta=\sqrt{\varepsilon}\) for arbitrarily small positive tails (Proposition~\ref{prop:balanced}). The observations \(Mx\) for distinct nonzero \(x\) are pairwise independent but may satisfy linear relations, and the two types of observations share a bit.

Filmus, Li and Minzer~\cite[Theorem~1.3]{FLM} prove a stability theorem on the full binary Grassmann scheme, with errors relative to the variance and both dimension and codimension sufficiently large. Their approximants use sums of point and hyperplane indicators, allowing complementation. Here the domain consists of the complements of a fixed subspace. We require no Boolean extension to the full Grassmannian and measure the distance to the exact Boolean family on matrices.

\section{Fourier support and a matching of size three}\label{sec:matching}
Fix a nontrivial additive character \(\psi:K\to\C^\times\). For \(A:W\to V\) put
\[
 \chi_A(M)=\psi(\tr(AM)),\qquad
 \wh f(A)=\E_{M\in\SpaceM} f(M)\overline{\chi_A(M)} ,
\]
using uniform averages. The trace pairing is nondegenerate. A nonzero rank-one index has the form \(xh:w\mapsto xh(w)\), and \(\chi_{xh}(M)=\psi(hMx)\). Grouping characters by \(x\) shows that the real degree-at-most-one space consists precisely of the real functions with \(\wh f(A)=0\) for \(\rk A>1\). Indeed, functions of \(Mx\) have only indices in \(xW^*\), and conjugate terms recombine over \(\R\). Grouping by \(h\) gives the transposed assertion. Equivalently, the eigenvalue of adjacency at rank \(r\) is
\[
 \frac{1}{q-1}\sum_{u\in W\setminus\{0\}}\sum_{\alpha\in V^*\setminus\{0\}}
          \psi(\alpha Au)=\frac{q^{m+n-r}-q^m-q^n+1}{q-1},
\]
since the inner sum is \(q^n-1\) if \(Au=0\) and \(-1\) otherwise. The first two eigenspaces thus give the same degree convention.

For a function of degree at most one let \(G_f\) be the bipartite graph on \(\PP(V)\) and \(\PP(W^*)\) with an edge \(([x],[h])\) whenever a nonzero multiple of \(xh\) is active, meaning that its Fourier coefficient is nonzero. A pair \(([x_0],[h_0])\) \emph{covers} \(G_f\) if every edge meets one of its vertices.

\begin{lemma}[Cover and matching]\label{lem:cover}
For Boolean \(f\) of degree at most one,
\[
 f\in\pclass_q(m,n)\quad\Longleftrightarrow\quad
 G_f\text{ has a covering pair}\quad\Longleftrightarrow\quad
 G_f\text{ has no matching of size three}.
\]
\end{lemma}
\begin{proof}
A rule on a single level, extended by zero off that level, is a function of its chosen observation. Summing these terms gives a cover. Conversely a cover gives
\(f(M)=a(Mx_0)+b(h_0M)\) by grouping the Fourier terms, with real \(a,b\). On each level \(c\), the pair of observations ranges over the full product
\[
       \{y: h_0y=c\}\times\{z:zx_0=c\}.
\]
If both summands varied on this product, the sum would take at least three values, by varying one argument at a time from the two minima to the two maxima. This proves the equivalence of the first two conditions, as in \cite[Lemma~2.1]{Pez}.

A cover precludes a matching of size three. Conversely, by K\H{o}nig's bipartite matching theorem, absence of such a matching gives a vertex cover of size at most two. If the two vertices are on the same side, the function is a sum of two functions of independent observations. Indeed \(Mx_1,Mx_2\) can be prescribed arbitrarily for independent \(x_1,x_2\), and dually for the other side. One summand is constant by Booleanity. Hence a pair with one vertex on each side suffices in every case.
\end{proof}

We will use two elementary facts about restriction. First, an index \(A\) restricts in \eqref{eq:section} to \(\pi A\iota\), with a constant phase. Thus degree cannot increase, and any cover descends to a cover, replacing an unused direction arbitrarily. Second, if \(b\) is a function on a finite vector space \(B\), \(\lambda\in B^*\), and \(\wh b(\lambda)\ne0\), then for every subspace \(D\le B\) some translate \(y+D\) retains the frequency \(\lambda|_D\). Indeed, writing \(b_y(d)=b(y+d)\) for \(d\in D\), one has
\begin{equation}\label{eq:average}
    \E_{y\in B}\overline{\psi(\lambda y)}\,
        \wh{b_y}(\lambda|_D)=\wh b(\lambda).
\end{equation}
In particular the coefficient on the left cannot vanish for all \(y\). Preserving several specified frequencies on a \emph{common} section requires more care.

\begin{lemma}[Conditioning on observations]\label{lem:fibre}
Let \(X\le V\), \(D\le W^*\) have dimensions \(a,b\), and fix compatible values of \(Mx\) and \(hM\) for \(x\in X,\ h\in D\). A Fourier character indexed by \(A\) is constant on this fibre exactly when \(A(D^\perp)\subseteq X\). In particular, a rank-one character \(xh\) is constant there precisely when \(x\in X\) or \(h\in D\). For any real \(G\) of degree at most one, on every such fibre,
\begin{equation}\label{eq:fibre}
             \operatorname{Var}(G\mid\text{fibre})\le q^{a+b}\operatorname{Var}(G).
\end{equation}
\end{lemma}
\begin{proof}
The translation space is \(\Hom(V/X,D^\perp)\). The restricted index is \(D^\perp\xrightarrow{A} V\to V/X\), so conditioning retains exactly the stated characters. For a fixed nonzero restricted rank-one index \(\bar x\bar h\), choose one factorization. Each rank-one lift has a unique factorization lifting these particular factors, by reciprocal rescaling. There are \(q^a q^b\) pairs of lifts. Cauchy--Schwarz on each group of colliding coefficients and Parseval give \eqref{eq:fibre}, uniformly over all translations.
\end{proof}

\section{Preserving three directions}\label{sec:core}
\begin{lemma}[Reduction to two rows]\label{lem:two}
If a Boolean function of degree at most one lies outside \(\pclass_q(m,n)\), then, up to transposition, it has an affine section with two rows whose support graph contains a matching of size three.
\end{lemma}
\begin{proof}
Let \(X\) be the span in \(V\) of the active input lines. If \(\dim X\le2\), choose a plane \(D\) containing \(X\) and a projection \(V\to D\) fixing \(D\). Restricting to maps that factor through this projection retains all active indices, with no collisions. Lemma~\ref{lem:cover} gives the required matching on the resulting two-column section. Transpose it.

Suppose now that \(\dim X\ge3\). Take a matching of size three by Lemma~\ref{lem:cover}. We may arrange that its three input vectors \(x_i\) are independent. If they span a plane, take an edge with input outside it. Replace the edge of the matching with the same right endpoint if one exists, and otherwise replace any edge. The two retained input lines span the old plane.

Choose active indices \(x_i h_i\), \(1\le i\le3\), of this matching. There is a plane \(U\le W\) on which the three restrictions \(h_i|_U\) are nonzero and pairwise nonproportional. If the \(h_i\) span a plane, identify that plane with \(K^2\) and extend the map to \(W^*\). If they are independent, send them to \((1,0),(0,1),(1,1)\) and extend. The image of the dual injection in \(W\) is the desired \(U\).

Choose one representative per input line, using the \(x_i\) on the matching. Grouping by these lines gives the expansion
\begin{equation}\label{eq:profile}
 f(M)=\E f+\sum_{[x]\in\PP(V)} b_x(Mx),
 \qquad \E b_x=0,\qquad \wh b_x(h)=\wh f(xh)\quad(h\ne0).
\end{equation}
By \eqref{eq:average} choose \(y_i\in W\) so that \(u\mapsto b_{x_i}(y_i+u)\) on \(U\) has a nonzero coefficient at \(h_i|_U\). Independence allows one matrix \(M_0\) satisfying \(M_0x_i=y_i\) for all three \(i\). Restrict \(f\) to \(M_0+\Hom(V,U)\). Every nonzero index from the profile of \(x\) still has image \(\langle x\rangle\). Thus the three selected coefficients cannot be cancelled by profiles on other lines. All three edges survive.
\end{proof}

\begin{lemma}[At most three columns]\label{lem:three}
Let \(\dim W=2\). If the support graph of a function of degree at most one contains a matching of size three, so does the support graph of some affine section with two rows and two or three columns.
\end{lemma}
\begin{proof}
Choose the three active indices \(x_i h_i\). Since the \(h_i\) represent three distinct lines of \(W^*\), write
\[
                        h_3=\alpha h_1+\beta h_2,\qquad
                        \alpha,\beta\in K^\times .
\]
Choose a plane \(E\le V^*\) such that the restrictions \(x_i|_E\) are nonzero and pairwise nonproportional, viewing \(V\) as its bidual. The same plane construction as in Lemma~\ref{lem:two} applies. Group the expansion by the right endpoints this time,
\[
                 f(M)=\E f+\sum_{[h]\in\PP(W^*)} p_h(hM).
\]
With the representatives \(h_i\) we have \(\wh p_{h_i}(x_i)\ne0\). By \eqref{eq:average} choose \(z_i\in V^*\) such that \(e\mapsto p_{h_i}(z_i+e)\) on \(E\) has a nonzero coefficient at \(x_i|_E\).

The three translations need not satisfy the relation among the \(h_i\). Enlarge \(E\) by their discrepancy, setting
\begin{equation}\label{eq:discrepancy}
                D=E+\langle z_3-\alpha z_1-\beta z_2\rangle .
\end{equation}
Choose \(M_0\) with \(h_1 M_0=z_1\) and \(h_2 M_0=z_2\). Then
\[
                        z_i+E\ \subseteq\ h_i M_0+D
                        \qquad(1\le i\le3).
\]
Let the two rows vary freely in \(D\) about \(M_0\). This is an affine section with \(\dim D\le3\) columns, using the quotient \(V\to D^*\). Each function \(d\mapsto p_{h_i}(h_iM_0+d)\) on \(D\) must have some active frequency \(\xi_i\in D^*\) restricting to \(x_i|_E\). Otherwise Fourier restriction to the smaller translate \(z_i+E\) would give zero at that frequency. We need not have \(\xi_i=x_i|_D\). The prescribed restrictions to \(E\) already ensure that the \(\xi_i\) are nonzero and pairwise nonproportional, and different right endpoints cannot contribute to the same nonzero index. Hence the section contains the matching \(([\xi_i],[h_i])\).
\end{proof}

\paragraph{Why the translations matter.}
On \(V^*=\F_2^3\), consider the real function of two rows \(r,s\)
\[
 (-1)^{r_1}\one_{\{r_3=0\}}+
 (-1)^{s_2}\one_{\{s_3=0\}}+
 (-1)^{r_1+s_1+r_2+s_2}\one_{\{r_3+s_3=1\}}.
\]
The three profiles have frequencies projecting to \((1,0),(0,1),(1,1)\) on the first two coordinates. No fixing of the third column retains all three, since their conditions are incompatible. This illustrates the issue with a prescribed plane in Lemma~\ref{lem:three}, which does not assume Booleanity.

\begin{proof}[Proof of Theorem~\ref{th:finite}]
The forward implication follows from the descent of a cover. If \(f\) has an active index \(A\) of rank at least two, take an invertible two-by-two minor \(\pi A\iota\) using a coordinate projection \(\pi\) and inclusion \(\iota\). By \eqref{eq:average} on the matrix space some fixing of the other entries retains this rank-two frequency. That coordinate square lies outside \(\pclass_q(2,2)\).

Otherwise \(f\) has degree at most one. If it lies outside the family, apply Lemmas~\ref{lem:two} and~\ref{lem:three}. Sections of sections are sections by composition in \eqref{eq:section}, and transposing a section exchanges its sizes. The surviving matching violates Lemma~\ref{lem:cover}.
\end{proof}

\section{The binary two-row argument}\label{sec:base}
For two binary rows, distinct vertices are adjacent exactly when they agree in \(r\), \(s\) or \(r+s\). This is the Latin-square graph for addition in \(V^*\). The two-row classification follows from Bailey et al.~\cite[preprint, Theorem~5.4 and end of \S5]{BCGG}, who credit this case to Gavrilyuk and Goryainov. A nonconstant Boolean vector in the first two eigenspaces gives an equitable bipartition, since its adjacency image is affine in the vector. The index-two subgroups in their description are kernels of evaluation at \(x\ne0\). Here is a direct proof.

\begin{lemma}\label{lem:periods}
Let \(B\) be a finite vector space over \(\F_2\), and let \(a,b,d:B\to\R\). Suppose
\[
                     a(r)+b(s)+d(r+s)\ \in\ \{0,1\}
                         \qquad(r,s\in B).
\]
There is a subspace \(P\le B\) of codimension at most one such that at least two of \(a,b,d\) are constant on every coset of \(P\).
\end{lemma}
\begin{proof}
Reduce the displayed sum modulo the integers. Subtract the instances at \((r,0)\) and \((0,s)\), and add the instance at \((0,0)\). This shows that
\[
          \lambda(t)=d(t)-d(0)\pmod{\mathbb Z}
\]
is an additive map into \(\R/\mathbb Z\). The increments \(a(t)-a(0)\) and \(b(t)-b(0)\) reduce to \(-\lambda(t)\). Since \(2t=0\), the image is contained in \(\{0,\tfrac12\}\) modulo the integers. Thus \(P=\ker\lambda\) has codimension at most one.

Fix \(u\in P\). Write \(\Delta_u a(r)=a(r+u)-a(r)\), and similarly for the other functions. All three differences are integer valued. Each nonzero difference takes a positive value somewhere, as translating its argument by \(u\) reverses the sign. Changing \((r,s)\) to \((r+u,s+u)\) gives
\[
                    \Delta_u a(r)+\Delta_u b(s)\in\{-1,0,1\}.
\]
The two arguments are independent, so the two differences cannot both be nonzero functions. Changing just \(r\) gives the same conclusion for \(a,d\), since \(r,r+s\) vary independently. Changing just \(s\) handles \(b,d\).

Let \(P_a,P_b,P_d\) be the subspaces of \(P\) consisting of periods of the respective functions. The union of any two is \(P\). A vector space cannot be the union of two proper subspaces. For incomparable subspaces \(U_1,U_2\), adding a vector in \(U_1\setminus U_2\) to one in \(U_2\setminus U_1\) gives a vector in neither. At least two of the three subspaces therefore equal \(P\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:binary}]
First suppose \(m=2\). Grouping frequencies according to the three nonzero covectors on \(\F_2^2\) writes \(f\) as \(a(r)+b(s)+d(r+s)\) on rows \(r,s\in V^*\). Apply Lemma~\ref{lem:periods}. If \(P=V^*\), only one summand can vary. Otherwise \(P=\{r:rx=0\}\) for some \(x\ne0\). Two summands then depend only on \(Mx=(rx,sx)^\top\). The third is a function of \(hM\) for one fixed \(h\ne0\). This gives a cover, so \(f\in\pclass_2(2,n)\) by Lemma~\ref{lem:cover}. Lemma~\ref{lem:two} excludes a counterexample in any dimensions. Conversely each member of the family is of degree at most one by the level decomposition.
\end{proof}

\begin{cor}[Field dichotomy]\label{cor:dichotomy}
For every \(m,n\ge2\), all Boolean functions of degree at most one belong to \(\pclass_q(m,n)\) if and only if \(q=2\).
\end{cor}
\begin{proof}
Theorem~\ref{th:binary} handles \(q=2\). For odd \(q\), Filmus and Ihringer~\cite[Theorem~6.4, v4]{FI} give a two-by-two example outside the proposed family. For even \(q>2\) the four-character example of \cite[Theorem~1.3]{Pez} can be recalled briefly. Choose \(a,b\) independent over \(\F_2\) and put \(A_t=(1,t)^\top(1,t)\) for \(t\in\{0,a,b,a+b\}\). Then
\[
            \tfrac12+\tfrac14
          \big(\chi_{A_0}+\chi_{A_a}+\chi_{A_b}-\chi_{A_{a+b}}\big)
\]
is Boolean because every character is sign-valued, the four indices sum to zero and the four signed terms have product \(-1\). Its four disjoint edges admit no cover.
In either case pull back the example along the projection to the top left two-by-two block. This preserves Booleanity and degree. On the Fourier side it pads the indices by zeros, embedding both sets of directions injectively. The matching of size three given by Lemma~\ref{lem:cover} therefore persists, as in \cite[Corollary~2.2]{Pez}.
\end{proof}

\section{Counting by weight}\label{sec:count}
Return to \(q=2\). The weight of \(f\) is the number of matrices where it takes the value one. Put \(a=2^m\), \(b=2^n\), \(D=2^{mn}\), \(X=b-1\) and \(H=a-1\). Write \(B(j,e)=(1+t^e)^j-1-t^{je}\) for the polynomial counting nonconstant choices on \(j\) cells of size \(e\).

\begin{prop}\label{prop:count}
The weight enumerator of all Boolean functions of degree at most one is
\begin{align*}
 \sum_f t^{|\supp f|}
   &=1+t^D+X B(a,D/a)+H B(b,D/b)-2XH t^{D/2}\\
   &\hspace{12mm}{}+2XH B(a/2,D/a) B(b/2,D/b).
\end{align*}
\end{prop}
\begin{proof}
A nonconstant function of \(Mx\) determines the direction of \(x\), by independence of observations in distinct directions. The same holds for \(hM\). A function of both types separately depends only on the common scalar, since all pairs occur on each level. We subtract one copy each of \(hMx\) and its complement per pair.

A function that cannot be read from any single observation must use \(Mx\) nontrivially on one level and \(hM\) nontrivially on the other. Indeed, a constant level could be read from either observation. For such a mixed function the covering pair is unique. Two distinct covers with a common endpoint force all edges to meet that endpoint. Two covers with no common endpoint leave at most the two opposite edges in their intersection. Their two input vertices would suffice, forcing a single observation by Lemma~\ref{lem:cover} and its proof.

For a fixed pair the type on each nonconstant level is unique by independence within the level. There are two assignments of types to levels. Each of the \(a/2\) available values of \(Mx\) contributes \(D/a\) matrices when selected, and each of the \(b/2\) row values contributes \(D/b\). The two choices are independent and both must be nonconstant.
\end{proof}

At \(t=1\) the formula becomes
\[
  2+X(2^a-2)+H(2^b-2)-2XH+2XH(2^{a/2}-2)(2^{b/2}-2).
\]
This gives \(140\), \(1\,996\) and \(22\,668\) functions for \(2\times2\), \(2\times3\) and \(3\times3\), respectively, counting constants and distinguishing complements. For \(3\times3\), writing \(u=t^{64}\), the enumerator is
\[
  1+112u+1\,960u^2+5\,488u^3+7\,546u^4+5\,488u^5+1\,960u^6+112u^7+u^8 .
\]

\section{A quantitative test on binary squares}\label{sec:quant}
For a Boolean function \(f\) on binary matrices, let \(R(f)\) be the probability that a random affine square \(g(N)=f(M_0+\iota N\pi)\) lies outside \(\pclass_2(2,2)\). Take \(M_0,\iota,\pi\) independently and uniformly among matrices, injections and surjections as in \eqref{eq:section}, with \(a=b=2\). Thus the test reads sixteen values and accepts precisely the \(140\) tables counted above. Write
\[
  \varepsilon_r(f)=\sum_{\rk A=r}|\wh f(A)|^2,\qquad
  \varepsilon(f)=\sum_{r\ge2}\varepsilon_r(f),\qquad
  \delta(f)=\min_{u\in\pclass_2(m,n)}\Pr_M[f(M)\ne u(M)] .
\]
By Parseval, \(\varepsilon\) is the squared distance to the real degree-at-most-one space under the uniform measure. The quantity \(\delta\) is the distance to its Boolean members.

\begin{prop}[Rejection probability]\label{prop:test}
Set \(\beta_j=(1-2^{-j})(1-2^{1-j})\) and \(p_r=\beta_r\beta_2/(\beta_m\beta_n)\) for each possible rank \(r\ge2\). Then
\begin{equation}\label{eq:test}
 4\sum_{r\ge2}p_r\varepsilon_r(f)
 \ \le\ R(f)\ \le\
 \frac{128}{3}\sum_{r\ge2}p_r\varepsilon_r(f).
\end{equation}
Both constants are sharp for each \(m,n\ge2\). In particular,
\[
 \frac9{16}\varepsilon(f)\le R(f)\le
             \min\big\{\tfrac{128}{3}\varepsilon(f),\,16\delta(f)\big\}.
\]
\end{prop}
\begin{proof}
For fixed \(\iota,\pi\), the Fourier coefficient of \(g\) at \(B\) is the sum of \(\wh f(A)\chi_A(M_0)\) over \(\pi A\iota=B\). Averaging its squared modulus over \(M_0\) kills all cross terms. For rank \(r\ge2\), the probability that \(A\iota\) is injective is \(\beta_r/\beta_m\). Indeed, two independent uniform draws from \(W\) have linearly independent images with probability \(\beta_r\), and we condition on linear independence in \(W\). Given injectivity, the probability that \(\pi\) is invertible on the image is \(\beta_2/\beta_n\), by restricting two random covectors and conditioning in the same way. Hence
\begin{equation}\label{eq:energy}
                 \E\varepsilon(g)=\sum_{r\ge2}p_r\varepsilon_r(f).
\end{equation}

On a square, \(256\varepsilon(g)\) is the sum of the squares of the six integers \(16\wh g(B)\) for invertible \(B\). For odd weight all six are odd. For even weight they are even and their sum is divisible by four. Indeed the six invertible binary matrices sum to zero over \(\F_2\), since each position contains four ones. Thus at each input the six signs have product one and sum congruent to two modulo four. Summing over the support gives the divisibility. A single nonzero integer of magnitude two is therefore impossible. Consequently, on rejection,
\[
                   3/128\le\varepsilon(g)\le\operatorname{Var}(g)\le1/4 .
\]
On acceptance the energy vanishes. This proves \eqref{eq:test}. A function \((1+\chi_A)/2\) with \(\rk A=2\) attains the lower bound, since each rejecting restriction has energy \(1/4\). A singleton indicator attains the upper bound, since every nonempty restriction is a singleton of energy \(3/128\). Now \(9/64\le p_r\le1\). The bound by \(16\delta\) follows by a union bound over the sixteen inputs, each marginally uniform, comparing with a closest member of the family.
\end{proof}

\begin{prop}[Obstruction to a linear distance bound]\label{prop:obstruct}
Let \(m\ge3\), \(n\ge2\), \(a=2^m\), and take independent \(x_1,x_2\in V\). For the function \(f(M)=\one_{\{Mx_1=0\ \mathrm{or}\ Mx_2=0\}}\) one has
\[
  \delta(f)=\frac{a-1}{a^2},\qquad
  \varepsilon(f)=\frac{(a-1)(a-2)}{a^4},\qquad
  R(f)=\frac{16\beta_2}{a^2\beta_n}.
\]
In particular, no estimate \(\delta(f)\le C R(f)^\gamma\) with \(\gamma>1/2\) holds uniformly in the dimensions. The same applies with \(\varepsilon(f)\) in place of \(R(f)\).
\end{prop}
\begin{proof}
On every fibre \(hM=z\) the conditional probability of each event is zero or \(2/a\). Their union has probability at most \(4/a\le1/2\). For any covering pair, a level using the row observation can therefore be replaced by zero without increasing error. It remains to optimize over \(Mx\) alone. For \(x\notin\{0,x_1,x_2\}\) each event has conditional probability \(1/a\) on every fibre. For \(x=x_i\) the optimal choice is the indicator of the corresponding event, missing exactly the other event outside the first. This gives \(\delta\).

Only the intersection term in inclusion--exclusion contributes above rank one. The indicator of the intersection has indices \(x_1h_1+x_2h_2\), each with coefficient \(1/a^2\), and precisely \((a-1)(a-2)\) ordered pairs of covectors are independent. This gives \(\varepsilon\).

On a random square the two projected vectors \(\pi x_i\) are independent with probability \(\beta_2/\beta_n\). Otherwise the union uses at most one observation. Given independence, rejection occurs exactly when both \(M_0x_i\) lie in the image of \(\iota\), with probability \((4/a)^2\). Indeed both events then restrict to nonempty fibres meeting in one point. Their intersection contributes nonzero rank-two coefficients, while their separate indicators do not. This proves the last formula and the exponent claim.
\end{proof}

In particular, for the functions of Proposition~\ref{prop:obstruct}, keeping \(n=2\) and letting \(m\) grow gives
\[
           \delta(f)/\sqrt{\varepsilon(f)}\longrightarrow1,\qquad
           \delta(f)/\sqrt{R(f)}\longrightarrow1/4 .
\]
This is already an obstruction with one dimension fixed. The next example addresses a different question. Can one improve the exponent by requiring the function to be balanced?

\begin{prop}[Balanced examples]\label{prop:balanced}
Write \(c=M_{11}\). Let \(A\) be any Boolean function of the first column with its first entry deleted and \(B\) any Boolean function of the first row with its first entry deleted. Assume their means \(p,s\) are at most \(1/2\). Define \(f\) by flipping \(c\) whenever \(A=1\) or \(B=1\). Then
\[
  \E f=\tfrac12,\qquad
  \delta(f)=\min\{p(1-s),s(1-p)\},\qquad
  \varepsilon(f)=p(1-p)s(1-s).
\]
In particular, for equal means \(p=s\), one has \(\delta(f)=\sqrt{\varepsilon(f)}\).
\end{prop}
\begin{proof}
The variables \(A,B,c\) are independent and \(c\) is fair. Hence \(f\) is balanced, with
\[
                   f=c+(-1)^c(A+B-AB).
\]
Only the last product can have frequencies of rank greater than one. In its expansion the Fourier masks on the two off-diagonal parts are arbitrary and the central bit of the mask is one. The rank is two exactly when both off-diagonal masks are nonzero. Indeed a nonzero entry on each side gives an invertible minor, and all entries lie in the first row or the first column. Parseval on the two parts gives the product of the variances for the tail.

Put \(x_*=e_1\) and \(h_*=e_1^\top\). For this pair, conditional on \(c\), the best column predictor flips \(c\) exactly on \(A=1\). Its error is \(s(1-p)\), and the row predictor gives error \(p(1-s)\). Mixing the choices on the two levels cannot lower the smaller error.

If a pair keeps \(x_*\) but uses \(h\ne h_*\), then even given \emph{both} \(Mx_*\) and \(hM\), the off-diagonal part of the first row is uniform. In fact each other column is constrained by \(h\) alone, independently, and \(h_*\) is independent of \(h\). The best predictor therefore still has error \(s(1-p)\). Transpose for a pair keeping just \(h_*\).

Finally suppose \(x\ne x_*, h\ne h_*\). Of the nonconstant rank-one terms, only the one at \(xh_*\) can contribute to \(\E[f\mid Mx]\), as every such term meets \(x_*\) or \(h_*\). Its coefficient has magnitude at most \((1-p)s\), since it is either zero or \(1-p\) times a nonconstant Fourier coefficient of \(B\). Likewise \(\E[f\mid hM]\) differs from \(1/2\) by at most \((1-s)p\). Each level is a union of whole fibres of either chosen observation. The error on every such fibre is at least
\[
      \tfrac12-\max\{p(1-s),s(1-p)\}\ge \min\{p(1-s),s(1-p)\},
\]
using \((1-2p)(1-2s)\ge0\). This proves the claimed distance.
\end{proof}

For \(k\times k\) matrices let \(A,B\) indicate that the corresponding off-diagonal parts are zero. Then \(p=s=2^{1-k}\) tends to zero while \(\E f=1/2\). The shared bit permits a sparse union on both levels with opposite default outputs. Even at fixed variance, a linear bound in the squared Fourier tail fails.

\section{Stability for two binary rows}\label{sec:stab}
A sparse union can be close to a sum while remaining much farther from a single event. A related phenomenon occurs on thin slices of the Boolean cube, as discussed by Filmus~\cite{Fil}. Here the comparison class also contains mixed rules. Proposition~\ref{prop:obstruct} optimizes over that full class. The estimate on pairs of variations in \eqref{eq:varpair} is also needed for the higher-dimensional proof.

\begin{theorem}[Two-row stability]\label{th:stable}
If \(\min(m,n)=2\), then every Boolean function on binary \(m\times n\) matrices satisfies
\[
                         \delta(f)\le 22\sqrt{\varepsilon(f)} .
\]
The exponent \(1/2\) is best possible uniformly over these sizes, also with \(R(f)\) in place of \(\varepsilon(f)\) and a change of constant.
\end{theorem}

\begin{proof}
By transposition take \(m=2\), write \(B=V^*\), and use uniform independent rows \(r,s\in B\). Put \(\varepsilon=\varepsilon(f)\). We may suppose \(\varepsilon<1/1024\), since otherwise the bound is trivial. The orthogonal projection to the degree-at-most-one space is
\[
 G(r,s)=a_1(r)+a_2(s)+a_3(r+s)-2\E f,\quad
 (a_1,a_2,a_3)=(\E[f\mid r],\E[f\mid s],\E[f\mid r+s])
\]
where the conditional means are viewed as functions on \(B\). Indeed the three coordinates are pairwise independent, so their centered spaces are orthogonal. Write \(e=f-G\), with \(\E e^2=\varepsilon\).

\smallskip\noindent\textit{A common space of approximate periods.}
For \(i\in\{1,2,3\}\) and \(u\in B\) put \(Z_i(t,u)=\exp(2\pi\mathrm{i}\Delta_u a_i(t))\), where \(t\) is uniform on \(B\). Its mean \(k_i(u)\) is real since the difference changes sign under translation by \(u\). For any two of the three summands, translate the rows to change just these two arguments by \(u\), as in Lemma~\ref{lem:periods}. Their arguments are independent. Since the change in \(f\) is integral and the change in \(e\) has squared norm at most \(4\varepsilon\), we have
\[
 k_i(u) k_j(u) \ge 1-8\pi^2\varepsilon=1-\eta
 \quad(i\ne j),
\]
by taking the mean cosine of \(2\pi\) times the change in \(e\) and using \(\cos t\ge 1-t^2/2\). Thus the three means have a common sign \(\sigma(u)\), and each has magnitude at least \(1-\eta\). In particular
\[
                \|Z_i(\cdot,u)-\sigma(u)\|_2\le\sqrt{2\eta}.
\]
The identity \(Z_i(t,u+v)=Z_i(t,u)Z_i(t+u,v)\) and the triangle inequality give
\(\lvert\sigma(u+v)-\sigma(u)\sigma(v)\rvert\le3\sqrt{2\eta}<2\).
The signs agree exactly. Hence \(P=\ker\sigma\) has codimension at most one.

\smallskip\noindent\textit{Variation on cosets.}
For \(u\in P\) set
\[
 J_i(u)=\E_t|\Delta_u a_i(t)|^2,\qquad
 d(z)=\operatorname{dist}(z,\mathbb Z).
\]
Since \(1-\cos(2\pi z)\ge8d(z)^2\), we have
\(\E_t d(\Delta_u a_i(t))^2\le\eta/8=\pi^2\varepsilon\).
For \(s,t\in[0,1]\) the elementary inequality
\begin{equation}\label{eq:scalar}
        s^2t^2\le d(s)^2+d(t)^2+(s+t-1)_+^2
\end{equation}
holds, where \(a_+=\max(a,0)\). If one argument is at most \(1/2\), its squared distance alone suffices. Otherwise
\(s^2t^2-(s+t-1)^2=(1-s)(1-t)(st+s+t-1)\le (1-s)^2+(1-t)^2\).

Take the simultaneous translation for \(i\ne j\) and let \(s,t\) be the absolute values of its two summand differences. They are independent and at most one. Conditional on their magnitudes, whenever \(s+t>1\) the signs agree with probability \(1/2\), by independence and symmetry. On agreement the absolute change in \(e\) is at least \(s+t-1\), since \(f\) changes by at most one. Hence \(\E(s+t-1)_+^2\le 8\varepsilon\). Taking expectations in \eqref{eq:scalar} gives
\[
       J_i(u)J_j(u)\le (8+2\pi^2)\varepsilon\le28\varepsilon .
\]

For uniform \(u\in P\) write \(\bar J_i=\E_u J_i(u)\). By Parseval,
\[
           J_i(u)=2\sum_{\xi\in B^*}|\wh a_i(\xi)|^2
                                    (1-(-1)^{\xi(u)}).
\]
Any two factors of the form \(1-(-1)^{\xi(u)}\) have nonnegative covariance on \(P\). It is zero if one character is trivial or the two restricted characters are distinct, and one if they coincide and are nontrivial. Consequently
\begin{equation}\label{eq:varpair}
        \bar J_i\bar J_j\le\E_{u\in P} J_i(u)J_j(u)\le28\varepsilon
                    \qquad(i\ne j).
\end{equation}
At least two means are at most \(\sqrt{28\varepsilon}\).

Replace those two summands by their averages on the cosets of \(P\). Each squared loss is \(\bar J_i/2\), by sampling independently twice on a coset. The losses are centered and orthogonal to each other and to \(e\). Hence the resulting function \(H\) satisfies
\[
                    \|f-H\|_2^2\le\varepsilon+\sqrt{28\varepsilon}.
\]
As in the exact proof, \(H=A(Mx)+B_0(hM)\) for fixed nonzero \(x,h\), choosing \(x\) arbitrarily if \(P=B\).

\smallskip\noindent\textit{Boolean rounding.}
Fix one level \(hMx=c\). The observations form a uniform product by linearity, and the first has two values, labeled \(0,1\). Given the second observation \(y\), sample independent Boolean values \(F_j\) from the conditional laws of \(f\) at \((j,y)\), for \(j=0,1\). This allows \(f\) to vary within an observation fibre. Put \(Z=F_1-F_0\), \(t(y)=\E[Z\mid y]\), \(v=\frac12\sum_j\E\operatorname{Var}(F_j\mid y)\), and let \(\rho\) be the mean squared error of \(H\) on this level. As \(H(1,y)-H(0,y)\) is constant,
\[
    \rho\ge v+\tfrac14\operatorname{Var}(t(y)),\qquad
    \operatorname{Var}(Z)=2v+\operatorname{Var}(t(y)).
\]
The inequality follows from \(a^2+b^2\ge(a-b)^2/2\) applied to the two errors of the conditional means. Their difference is \(t(y)\) minus a constant.

For each \(k\in\{-1,0,1\}\) there is a rule using one observation with error at most
\(\frac12\E|Z-k|+v\). For \(k=\pm1\), use the two Boolean values with difference \(k\), for error \(\frac12\E|Z-k|\). For \(k=0\), predict the majority given \(y\). With \(p_j=\Pr[F_j=1\mid y]\) and \(p=(p_0+p_1)/2\), the conditional error is bounded by
\[
  2p(1-p)=\tfrac12\E[|Z|\mid y]+\tfrac12\sum_j p_j(1-p_j).
\]
Average the bound over an independent copy \(Z'\) as the choice of \(k\). Some rule has error at most
\[
 \tfrac12\E|Z-Z'|+v\le\tfrac12\E(Z-Z')^2+v
     =\operatorname{Var}(Z)+v\le4\rho ,
\]
using integrality. Combining the two levels yields
\(\delta(f)\le4(\varepsilon+\sqrt{28\varepsilon})\le22\sqrt{\varepsilon}\).
The exponent claims follow from Propositions~\ref{prop:test} and~\ref{prop:obstruct}, using transposition.
\end{proof}

\section{An initial approximation in all dimensions}\label{sec:coarse}
\begin{prop}\label{prop:coarse}
If \(\varepsilon=\varepsilon(f)\le2^{-28}\), then
\[
                    \delta(f)\le 60\varepsilon^{1/3}+480\sqrt{\varepsilon}.
\]
In particular a violation of \(\delta(f)\le 2^{13}\sqrt{\varepsilon(f)}\) would require \(0<\delta(f)<1/256\).
\end{prop}

For any real function \(f\), give the edge \((x,h)\), \(x,h\ne0\), weight \(w_{xh}=|\wh f(xh)|^2\). Define \(I(f)\) to be the sum of products of weights over \emph{ordered} matchings of size three with linearly independent input vectors \(x_1,x_2,x_3\). Put
\[
 d=\min_{|S|\le2}\sum_{\text{edges avoiding }S} w_{xh},
 \qquad
 b=\min_{\substack{T\le V\\\dim T=2}}\ \sum_{x\notin T,\,h\ne0}w_{xh},
\]
where \(S\) may contain vertices on either side.

\begin{lemma}[Eight successive draws]\label{lem:lower}
For \(t=\min(d,b)\) one has \(t^3\le56I(f)\).
\end{lemma}
\begin{proof}
If \(t=0\) the result is immediate. Assume \(t>0\). At each step draw an edge from a specified set, with probabilities proportional to the weights on that set. Repetitions are allowed. Each set will have weight at least \(t\), even after conditioning on the complete history.

First draw an unrestricted edge. For each of its two endpoints \(v\), draw an edge \(e_v\) avoiding \(v\). For each of the four choices of \(v\) and an endpoint \(w\) of \(e_v\), draw an edge avoiding both \(v,w\). Each of the seven sets used so far has weight at least \(d\). No two vertices cover the seven draws. A cover would have to contain some \(v\) on the first edge, then an endpoint \(w\) of \(e_v\), and would miss the draw avoiding both.

By K\H{o}nig's theorem choose a matching of size three among the draws, breaking ties by a fixed order. If its inputs span a plane, draw an eighth edge with input outside that plane, from a set of weight at least \(b\). As in Lemma~\ref{lem:two}, replace the matching edge sharing its right endpoint, or any edge if there is none. The new inputs are independent. If the matching already had independent inputs, make an unrestricted eighth draw.

At any three prescribed times in increasing order, the probability of drawing given edges \(e_1,e_2,e_3\) in that order is at most \(w_{e_1}w_{e_2}w_{e_3}/t^3\), by successive conditioning. Some triple of times always witnesses the required matching. A union bound gives \(1\le\binom83 I(f)/t^3\).
\end{proof}

\begin{lemma}[Weighted restriction]\label{lem:upper}
For every Boolean \(f\) on binary matrices,
\[
                          I(f)\le (1250/3)\,\varepsilon(f).
\]
\end{lemma}
\begin{proof}
\textit{Two rows.}
First let \(g\) be Boolean on two rows. We claim \(I(g)\le(21/2)\varepsilon(g)\). Let \(w_i\) be the total weight in each of the three row directions. If \(\varepsilon(g)\ge1/1024\), then
\( I(g)\le 6w_1w_2w_3\le6(1/12)^3=1/288\)
since \(\sum_i w_i\le1/4\). Otherwise use \(P\) from the proof of Theorem~\ref{th:stable}. Let \(v_i\) be the weight in row direction \(i\) with input outside \(P^\perp\). By Parseval and \eqref{eq:varpair},
\[
                v_i=\bar J_i/2,\qquad v_iv_j\le7\varepsilon(g)\quad(i\ne j).
\]
Any matching uses at least two inputs outside \(P^\perp\), which contains at most one nonzero vector. Fix an order on the three row directions, sum over the choice of two inputs required to lie outside \(P^\perp\), then restore the six orderings. This gives
\[
 I(g)\le 6(v_1v_2w_3+v_2v_3w_1+v_3v_1w_2)
           \le42\varepsilon(g)\operatorname{Var}(g)\le(21/2)\varepsilon(g).
\]

\smallskip\noindent\textit{Survival in expectation.}
Let \(F=P_1 f\). Choose \(M_0\) uniformly and \(\iota:\F_2^2\to W\) a uniform injection, independently. Restrict \(F,f\) to \(M_0+\iota N\) for \(N:V\to\F_2^2\), writing the restrictions as \(G,g\). Given \(\iota\), for nonzero \(x\in V\) and \(k\in(\F_2^2)^*\setminus\{0\}\),
\[
   \wh G(xk)=\sum_{h\iota=k}\wh f(xh)(-1)^{hM_0x}.
\]
Its mean square over \(M_0\) is \(\sum_{h\iota=k}w_{xh}\). For linearly independent inputs the three coefficients are independent, since they depend on independent values \(M_0x_i\).

For three distinct nonzero \(h_i\), the probability that \(h_i\iota\) are distinct and nonzero is at least \(3/32\). Before conditioning two uniform columns of \(\iota\) to be linearly independent, the probability is \(6/64\) for three independent covectors and \(6/16\) if their span has dimension two. In both cases success forces independent columns. Expanding the conditional products of mean squares gives
\begin{equation}\label{eq:survival}
                     \E I(G)\ge (3/32)I(f).
\end{equation}

\smallskip\noindent\textit{Controlling large restrictions.}
In \eqref{eq:profile} for \(F\) one has \(b_x(y)=\E[f\mid Mx=y]-\E f\). Its range lies in an interval of length one. Thus
\[
 L=\operatorname{Var}(G)=\sum_{x\ne0} L_x,\qquad
 L_x=\operatorname{Var}_{u\in\F_2^2} b_x(M_0x+\iota u)\le1/4 .
\]
Distinct inputs have disjoint nonzero frequencies. Condition on \(\iota\) and on the three values \(M_0x_i\) for a particular summand in \(I(G)\). This fixes that summand. In their span there are seven nonzero inputs, each contributing at most \(1/4\) to \(L\). For any input outside their span, \(M_0x\) is still uniform. The conditional expectation of its contribution is at most \(\E b_x^2\), and the sum of these bounds is at most \(\operatorname{Var}(f)\le1/4\). Multiplying by the fixed summand and summing gives
\[
\E[L I(G)]\le2\E I(G).
\]

\smallskip\noindent\textit{Comparison with the Boolean restriction.}
Put \(z=\|G-g\|_2^2\), so \(\E z=\varepsilon(f)\) and \(\varepsilon(g)\le z\). Let \(a,c\) be the vectors of rank-one coefficients of \(G,g\). Then \(\|a-c\|\le\sqrt z\), \(\|a\|=\sqrt L\) and \(\|c\|\le1/2\). The square root of the matching sum is the Euclidean norm of the third tensor power restricted to the specified triples. Telescoping the three factors gives
\begin{align*}
 \sqrt{I(G)}&\le \sqrt{I(g)}+(\|a\|^2+\|a\|\|c\|+\|c\|^2)\sqrt z\\
 &\le(\sqrt{21/2}+L+\sqrt L/2+1/4)\sqrt z
 \le (15/4+5L/4)\sqrt z .
\end{align*}
Here \(\sqrt{21/2}\le13/4\) and \(2\sqrt L\le L+1\).
If \(\E I(G)>0\), weight the law of the restriction by \(I(G)/\E I(G)\). The new mean of \(L\) is at most two. Jensen's inequality for the decreasing convex function \(s\mapsto(15/4+5s/4)^{-2}\) gives
\[
 \varepsilon(f)\ge\E\frac{I(G)}{(15/4+5L/4)^2}
        \ge \frac{\E I(G)}{(25/4)^2}
        \ge \frac{3}{1250} I(f)
\]
by \eqref{eq:survival}. If \(\E I(G)=0\), the same conclusion is immediate.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:coarse}]
Write \(\delta=\delta(f)\). The two lemmas give \(\min(d,b)\le29\varepsilon^{1/3}\), since \(56(1250/3)<29^3\).

\smallskip\noindent\textit{A plane on one side.}
If \(b\le29\varepsilon^{1/3}\), choose coordinates making a minimizing plane the span of the first two input vectors. By Parseval the mean conditional variance of \(f\) given the first two columns is at most \(b+\varepsilon\). Fix the other columns uniformly to obtain a function \(g\) on two columns. Its lift differs from \(f\) on an expected fraction at most \(2(b+\varepsilon)\), by sampling twice conditionally. Also \(\E\varepsilon(g)\le\varepsilon\), using the restriction of \(P_1f\) as a competitor. A two-column rule lifts to the full family by extending its input by zeros and reading only the first two entries of its row observation. Hence by Theorem~\ref{th:stable} and Jensen's inequality,
\[
  \delta\le2(b+\varepsilon)+22\sqrt{\varepsilon}
                   \le60\varepsilon^{1/3}+22\sqrt{\varepsilon}.
\]
Transposition gives the same conclusion for a plane on the other side. This covers the case when two minimizing vertices for \(d\le29\varepsilon^{1/3}\) are on the same side.

\smallskip\noindent\textit{Two opposite vertices.}
It remains to consider a pair \((x,h)\) missing weight \(d\le29\varepsilon^{1/3}\), adding a vertex if needed. Put \(Y=Mx\), \(Z=hM\), \(F=P_1f\), \(H=\E[F\mid Y,Z]\). By Lemma~\ref{lem:fibre}, \(H\) retains the constant and the rank-one frequencies incident to the pair. Thus
\[
 \|f-H\|_2^2=\varepsilon+d,\qquad
 \operatorname{Var}(F\mid Y,Z)\le4d .
\]
For the latter bound apply the lemma to \(F-H\). On each level of \(hMx\), \(Y,Z\) are independent and \(H\) is a sum of a function of \(Y\) and a function of \(Z\).

Set \(e=f-F\), and call a pair value bad if \(\operatorname{dist}(H,\{0,1\})\ge1/4\). Since \(F(1-F)=(2f-1)e-e^2\), we have
\[
 H(1-H)=\operatorname{Var}(F\mid Y,Z)+\E[F(1-F)\mid Y,Z]
                      \le4d+\E[|e|\mid Y,Z].
\]
Now \(d\le29\cdot 2^{-28/3}<9/200\). On a bad fibre with \(0\le H\le1\), the conditional mean of \(|e|\) is at least \(3/16-4d>1/160\). Outside \([0,1]\) on a bad fibre it is at least \(1/4\), by comparing \(H\) with the conditional mean of \(f\). The bad fraction \(\rho\) therefore satisfies \(\rho\le160^2\varepsilon\).

Let \(A\) be a nearest Boolean rounding of \(H\). On a fixed level write \(\rho_c\) for the bad fraction. Choose independent uniform anchors \(Y_*,Z_*\). At \((Y,Z)\) form the integer
\[
       B=A(Y,Z_*)+A(Y_*,Z)-A(Y_*,Z_*).
\]
If all four corners are good, additivity of \(H\) gives \(|B-A(Y,Z)|<4/4=1\). Averaging supplies fixed anchors with \(\Pr[B\ne A]\le4\rho_c\). If the anchor bit is zero, \(B\) is the sum of two independent bits whose probabilities of being one have product at most \(4\rho_c\). Discarding the rarer one costs at most \(2\sqrt{\rho_c}\). For anchor bit one apply the same argument to \(1-B\). Thus a single observation predicts \(A\) on the level with error at most \(4\rho_c+2\sqrt{\rho_c}\).

On good fibres where \(f\ne A\) one has \(|f-H|>3/4\). Combining the levels gives
\[
 \delta\le(16/9)(\varepsilon+d)+5\rho+2\sqrt{\rho}
             \le60\varepsilon^{1/3}+480\sqrt{\varepsilon},
\]
using \(\sqrt{\rho}\le160\cdot2^{-14}<1/5\).

Finally \(\delta>2^{13}\sqrt{\varepsilon}\) implies \(\varepsilon<2^{-28}\) as \(\delta\le1/2\). The bound just proved then yields \((1-480/8192)\delta<60\varepsilon^{1/3}\), hence \(\delta<64\varepsilon^{1/3}\). Cubing gives \(\delta<64^3/8192^2=1/256\).
\end{proof}

\section{Large corrections to a closest rule}\label{sec:conc}
\begin{prop}[Local stability]\label{prop:local}
If \(\delta(f)\le1/128\), then \(\delta(f)\le256\sqrt{\varepsilon(f)}\).
\end{prop}

Here and in Section~\ref{sec:finish} assume for a contradiction that
\begin{equation}\label{eq:small}
              0<\delta\le1/128,\qquad \varepsilon<\delta^2/256^2.
\end{equation}
Choose a closest rule \(u\) with directions \(x_0,h_0\). Fix its choice of observation on each level, even on a constant level. Write
\[
  D=f-u,\quad \gamma=\E D,\quad F=P_1 f,\quad G=P_1 D=F-u,\quad e=D-G=f-F.
\]
We have \(\E|D|=\E D^2=\delta\), \(|\gamma|\le\delta\) and \(\E e^2=\varepsilon\). For nonzero \(x,h\) define
\[
 \begin{aligned}
 a_x(y)&=\E[D\mid Mx=y],& b_h(z)&=\E[D\mid hM=z],\\
 f_x(y)&=\E[f\mid Mx=y],& f^h(z)&=\E[f\mid hM=z].
 \end{aligned}
\]
Replacing \(D,f\) by \(G,F\) does not change these conditional means. The sum of the variances of the \(a_x\) is at most \(\delta\), by their disjoint nonzero Fourier supports. The same holds for the \(b_h\).

We will show that most of the error cannot be concentrated on individual observations. A fourth-moment estimate will then rule out the remaining possibility of dispersed error. Throughout, \(\alpha=1/12\). Call a profile value \emph{intermediate} if its magnitude lies in \([\alpha,1-\alpha)\), and \emph{large} if its magnitude is at least \(1-\alpha\).

\begin{lemma}[Intermediate values]\label{lem:middle}
The sum over \(x\ne0\) of the probabilities that \(a_x(Mx)\) is intermediate is at most \(2048\varepsilon\). The same holds for the row profiles.
\end{lemma}
\begin{proof}
On a fibre \(Mx=y\) with mean \(a=a_x(y)\), integrality of \(D\) gives
\(\E[|D-a|\mid Mx=y]\ge 2|a|(1-|a|)\).
Indeed, for \(a\ge0\), the conditional probability of \(D=1\) is at least \(a\), and the positive part of \(D-a\) accounts for half its mean absolute deviation. For \(a<0\) use \(-D\). By Lemma~\ref{lem:fibre}, the conditional variance of \(G\) is at most \(2\delta\). On an intermediate fibre,
\[
           \E[|e|\mid Mx=y]\ge2\alpha(1-\alpha)-\sqrt{2\delta}\ge1/36.
\]
Let \(N\) count the intermediate column profiles and put \(s=\E N\). Distinct inputs give pairwise independent events, so \(\E N^2\le s+s^2\). Consequently
\(s/36\le\E[N|e|]\le\sqrt{(s+s^2)\varepsilon}\).
If \(s>0\), then \(s\le1296\varepsilon/(1-1296\varepsilon)\le2048\varepsilon\) by \eqref{eq:small}. Transpose for the row profiles.
\end{proof}

\paragraph{Consequences of minimality.}
On each level assigned to \(Mx_0\), the rule \(u\) must give a majority answer on each \(Mx_0\)-fibre, since we may flip a single answer. In particular \(|a_{x_0}|\le1/2\) there. The corresponding assertion holds on the levels assigned to \(h_0 M\). This handles ties as well.

Suppose \(a_x(y)\) is large. Put \(c=h_0y\). Then
\begin{equation}\label{eq:half}
              \E[u\mid Mx=y]=\E[u\mid h_0Mx=c].
\end{equation}
For \(x\ne x_0\), the only possible nonzero frequency of \(u\) with input \(x\) is \(xh_0\), which gives the identity. For \(x=x_0\), the level must have been assigned to the row observation by minimality, and the observations are independent on that level. In particular \(a_x(y)\ge1-\alpha\) implies that \(f_x(y)\ge1-\alpha\) and that the mean of \(u\) on this half-space is at most \(\alpha\). Negative large values give the complementary inequalities.

We will use two exact identities for conditional means. Write \(\mu=\E f\). For distinct nonzero \(x,x'\), we have
\begin{equation}\label{eq:twocol}
 \E[F\mid Mx=y,Mx'=y']
   = f_x(y)+f_{x'}(y')+f_{x+x'}(y+y')-2\mu .
\end{equation}
For \(hy=zx=c\), we have
\begin{equation}\label{eq:cross}
 \E[F\mid Mx=y,hM=z]
   = f_x(y)+f^h(z)-\E[f\mid hMx=c].
\end{equation}
In \eqref{eq:twocol}, Lemma~\ref{lem:fibre} retains the three nonzero inputs in the span. In \eqref{eq:cross} it retains the two incident sets of frequencies, whose intersection consists of the constant and the character of \(hMx\). In particular, if \(f_x(y),f_{x'}(y')\ge1-\alpha\) and \(\mu\le1/4+\alpha+\delta\), the mean in \eqref{eq:twocol} exceeds \(1+1/8\), since the third summand is nonnegative.

For \(x\ne0\) put \(p_x=\Pr[|a_x(Mx)|\ge1-\alpha]\), \(P=\sum_x p_x\). The variance bound on the profiles gives
\begin{equation}\label{eq:preP}
                       P\le\delta/(1-\alpha-\delta)^2<1/64.
\end{equation}

\begin{lemma}[Two distinct inputs]\label{lem:collide}
One has \(P-\max_x p_x\le22\sqrt{\varepsilon}\).
\end{lemma}
\begin{proof}
Fix distinct inputs and fibre values giving two large profiles. Their signs cannot be opposite. Indeed, the half-spaces in \eqref{eq:half} intersect in a set of measure \(1/4\). Opposite prescriptions would require \(u\) to disagree with at least one of the two bits there, whereas the two disagreement measures sum to at most \(\alpha\). Complement \(f,u\) together if necessary to take both signs positive. Their two half-spaces have union of measure \(3/4\), so \(\mu\le 1/4+\alpha+\delta\). By \eqref{eq:twocol}, the conditional mean of \(|e|\) on the joint fibre is at least \(1/8\), a conclusion invariant under complementation.

Let \(N\) count the large column profiles, \(J=N(N-1)\) and \(Q=\E J=\sum_{x\ne x'}p_xp_{x'}\), by pairwise independence. We have \(\E[J|e|]\ge Q/8\). To control multiplicities, condition on the two column values for any ordered pair. At most three nonzero inputs lie in its span. The number \(N'\) of large profiles outside the span has conditional mean at most \(P\), since each remaining observation is uniform. Two inputs in distinct nonzero cosets give independent observations conditionally, by linear independence modulo the span. Each coset has four elements. Counting ordered pairs in the same coset using the probability of just the first event gives
\[
 \E[(N')^2\mid y,y']\le4P+P^2,\qquad
 \E[J\mid y,y']\le6+5P+4P+P^2<7 ,
\]
where \(J\le(3+N')(2+N')\). Expanding one factor of \(J^2\) over the ordered pairs and conditioning each term on its two columns gives \(\E J^2\le7Q\). Thus \(Q/8\le\sqrt{7Q\varepsilon}\), so \(Q\le448\varepsilon\). Finally
\((P-\max_x p_x)^2\le P(P-\max_x p_x)\le Q\).
\end{proof}

\begin{lemma}[Changing the input direction]\label{lem:swap}
For every nonzero \(x\), \(p_x\le26\sqrt{\varepsilon}\). Consequently \(P\le48\sqrt{\varepsilon}\), and the same sum bound holds for the row profiles.
\end{lemma}
\begin{proof}
Fix a nonzero \(x\) and a bit \(c\), put \(Y=Mx\), \(Y_0=Mx_0\), \(Z=h_0M\), and let \(L=\{h_0Y=c\}\). By \eqref{eq:half}, large values of \(a_x\) on \(L\) all have the same sign. If none occur, the desired bound on this level is immediate. Otherwise complement \(f,u\) together if necessary to make them positive, preserving minimality and the magnitudes of all errors. Put
\[
          A=L\cap\{a_x(Y)\ge1-\alpha\},\quad p=\Pr(A)>0.
\]
Then \(\E[u\mid L]\le\alpha\). Write \(u=U(Y_0)+V(Z)\), extending each level rule by zero off the levels assigned to it. Both summands are Boolean and their supports are disjoint.

Consider a competitor using \(x,h_0\). On \(L\) it gives \(\one_A\). Off \(L\) it keeps \(u\) if \(x=x_0\), and gives \(V(Z)\) otherwise. The competitor is admissible because either observation determines \(L\), and the unchanged level when \(x=x_0\) already uses the same pair. Define
\[
 R=\begin{cases}\{U(Y_0)=1\},&x\ne x_0,\\ \varnothing,&x=x_0,\end{cases}
 \quad B=L\cap\{V(Z)=1\},\quad r=\Pr(R),\quad b=\Pr(B).
\]
On \(A\), the old conditional error is at least \(1-\alpha\) since \(\E[D\mid A]\ge1-\alpha\), and the new one is at most \(\alpha\). Off \(A\) a loss is possible only on \(R\cup B\). Indeed, when \(x=x_0\), the level \(L\) was assigned to \(Z\). Minimality of \(u\) now implies
\begin{equation}\label{eq:gain}
                         (1-2\alpha)p\le r+b.
\end{equation}

\smallskip\noindent\textit{The column cost.}
We claim \(p(r-2048\varepsilon)\le64\varepsilon\). Suppose \(r>0\), so \(x\ne x_0\). The event \(R\) is independent of \(L\), hence \(r+2b=\E[u\mid L]\le\alpha\). Since at least one old level was assigned to \(Y_0\), the support of \(V\) is contained in at most one old level. That level is independent of \(L\), as \(x\ne x_0\). Therefore \(\Pr[V(Z)=1,L^c]\le1/4\), and
\[
                         \mu\le r+b+1/4+\delta\le1/4+\alpha+\delta.
\]
On \(R\), \(f_{x_0}(Y_0)\ge1/2\) by the majority property. Discarding intermediate \(a_{x_0}\) values costs at most \(2048\varepsilon\) by Lemma~\ref{lem:middle} and leaves \(f_{x_0}(Y_0)\ge1-\alpha\), since \(u=1\) there. This remaining event depends only on \(Y_0\) and is independent of \(A\). On their intersection \eqref{eq:twocol} forces conditional mean squared error at least \(1/64\) on each joint fibre. This proves the claim.

\smallskip\noindent\textit{The row cost.}
Likewise on \(B\), discarding intermediate \(b_{h_0}\) values costs at most \(2048\varepsilon\) and leaves \(f^{h_0}(Z)\ge1-\alpha\). The remaining event depends only on \(Z\), as \(L=\{Zx=c\}\). Its intersection with \(A\) has probability at least \(2p(b-2048\varepsilon)\) by independence conditional on \(L\). Since \(\E[f\mid L]\le\alpha+2\delta\), the mean in \eqref{eq:cross} there is at least \(2-3\alpha-2\delta>3/2\). Hence \(p(b-2048\varepsilon)\le2\varepsilon\).

Multiplying \eqref{eq:gain} by \(p\) and using \eqref{eq:preP},
\[
           (5/6)p^2\le(66+4096p)\varepsilon\le130\varepsilon .
\]
Thus \(p\le13\sqrt{\varepsilon}\). The two levels give the bound on \(p_x\), and Lemma~\ref{lem:collide} gives the bound on \(P\). Transpose for the row profiles.
\end{proof}

\section{The fourth moment and the sharp exponent}\label{sec:finish}
For comparison with general fourth-moment estimates on spaces of linear maps see Ellis, Kindler and Lifshitz~\cite[Theorem~1.5]{EKL}. We give the rank-one calculation needed here.

\begin{lemma}\label{lem:four}
If \(T\) is a mean-zero real function of degree at most one on binary matrices, set \(A_x=\E[T\mid Mx]\), \(B_h=\E[T\mid hM]\). Then
\begin{equation}\label{eq:fourth}
 \E T^4\le 7\|T\|_2^4+2\sum_{x\ne0}\E A_x^4+2\sum_{h\ne0}\E B_h^4 .
\end{equation}
\end{lemma}
\begin{proof}
Apply Parseval to \(T^2\). The zero coefficient contributes \(\|T\|_2^4\). At a rank-one index \(xh\), two nonzero rank-one summands must share the input \(x\) or the row direction \(h\). They cannot share both, as their sum would then be zero. Thus the convolution there is the sum of the corresponding coefficients of \(A_x^2\) and \(B_h^2\). Squaring, using \((a+b)^2\le2a^2+2b^2\), and summing gives the last two terms by Parseval. At a rank-two index there are six ordered decompositions into two rank-one indices, one per ordered basis of its image. For each basis, the two coordinate forms of the index in this basis are the unique required row factors. Cauchy--Schwarz on these six products, followed by summation over rank-two indices, bounds their contribution by \(6\|T\|_2^4\). There are no higher ranks.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:local}]
Apply the lemma to \(T=G-\gamma\). Orthogonality gives
\[
             v=\E T^2=\E[TD]=\delta-\gamma^2-\varepsilon
                      \ge(63/64)\delta .
\]
By H\"older's inequality and \(\E|D|^{4/3}=\delta\),
\[
                 \E T^4\ge v^4/\delta^3\ge(63/64)^4\delta>0.9\delta .
\]
On the other hand \(A_x=a_x(Mx)-\gamma\). Where \(|a_x|<\alpha\), we have \(A_x^4\le(\alpha+\delta)^2 A_x^2\). Elsewhere \(A_x^4\le(1+\delta)^4\). Summing the probability estimates of Lemmas~\ref{lem:middle} and~\ref{lem:swap}, and using \(\sum_x\E A_x^2=v\le\delta\), gives
\[
 \sum_x\E A_x^4\le(\alpha+\delta)^2\delta
                    +(1+\delta)^4(2048\varepsilon+48\sqrt{\varepsilon}).
\]
The same bound holds on the other side. By \eqref{eq:small} and \eqref{eq:fourth},
\[
 \frac{\E T^4}{\delta}\le
 \frac7{128}+4\Big(\frac1{12}+\frac1{128}\Big)^2
 +4\Big(\frac{129}{128}\Big)^4
  \left(\frac{2048}{128\cdot256^2}+\frac{48}{256}\right)<0.87 .
\]
The contradiction proves the local estimate.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:sharp}]
A violation of the uniform estimate forces \(\delta<1/256\) by Proposition~\ref{prop:coarse}, contradicting Proposition~\ref{prop:local}. Theorem~\ref{th:stable} treats the two-row and two-column cases. The lower bound \(\varepsilon\le\delta\) follows since each Boolean rule in the family is an admissible real approximant. Proposition~\ref{prop:balanced} gives optimality of the exponent on balanced square examples, and Proposition~\ref{prop:obstruct} does so with one dimension fixed at two.
\end{proof}

\begin{cor}[A sixteen-query test]\label{cor:test}
For \(m,n\ge 2\) the rejection probability of Section~\ref{sec:quant} satisfies
\[
                    \frac9{2^{30}}\delta(f)^2\le R(f)\le16\delta(f).
\]
The power two in the lower bound cannot be decreased uniformly.
\end{cor}
\begin{proof}
Combine Theorem~\ref{th:sharp} with Proposition~\ref{prop:test}. The obstruction in Proposition~\ref{prop:obstruct} has \(R(f)\) of order \(\delta(f)^2\).
\end{proof}

\begin{prop}[A lower bound on the constant]\label{prop:constant}
Let \(f_k\) indicate the presence of a zero column in a binary \(k\times k\) matrix. Then
\[
             \lim_{k\to\infty}\frac{\delta(f_k)}{\sqrt{\varepsilon(f_k)}}=\sqrt 2 .
\]
\end{prop}
\begin{proof}
Put \(p=2^{-k}\) and take \(k\ge4\). On any row fibre \(hM=z\) the conditional probability of a zero column somewhere is at most \(2kp\le1/2\). Thus every level using this observation can be replaced by zero without increasing the error. If \(x\) is not a coordinate vector, each column is uniform given \(Mx\), so the conditional probability of the union is at most \(kp\). For \(x\) a coordinate vector, majority predicts exactly the event that the corresponding column vanishes, by independence. Therefore
\[
             \delta(f_k)=1-(1-p)^k-p\sim(k-1)p .
\]
To evaluate the tail, expand \(1-f_k\) as the product of the indicators of nonzero columns. Index a frequency by the covectors \(h_i\) acting on the individual columns. A nonzero \(h_i\) contributes a factor \(-p\), and a zero \(h_i\) contributes \(1-p\). Among tuples with a fixed set of \(r\ge2\) nonzero entries, exactly \(p^{-1}-1\) have rank one, since all their nonzero entries must coincide. Thus
\[
 \varepsilon(f_k)=\sum_{r=2}^k\binom{k}{r}
 \big((p^{-1}-1)^r-(p^{-1}-1)\big)p^{2r}(1-p)^{2(k-r)} .
\]
The term with \(r=2\) is asymptotic to \(\binom{k}{2}p^2\), and the rest is at most \(\sum_{r\ge3}\binom{k}{r}p^r=O((kp)^3)\). This proves the limit.
\end{proof}

In particular, if \(C_*\) is the smallest admissible constant in the upper bound of Theorem~\ref{th:sharp}, then
\[
                        \sqrt 2\le C_*\le 8192.
\]
It remains open here whether unions of rare column events attain the optimal ratio asymptotically or whether a different type of example gives a larger constant.

\end{document}